\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,tikz}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\hypersetup{pdftitle={A sharp vertex-index bound between a diamond and an affine-regular hexagon},pdfauthor={Robert Barritz}}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\vertset}{\operatorname{vert}}
\newcommand{\Cstar}{3+2\sqrt2}
\PaperTitle{A sharp vertex-index bound between a diamond and an affine-regular hexagon}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{30 October 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
Let \(D=\conv\{\pm e_1,\pm e_2\}\) and
\(H=\conv\{\pm e_1,\pm e_2,\pm(e_1+e_2)\}\).
We prove that every origin-symmetric planar convex body satisfying
\(D\subseteq K\subseteq H\) has a centered enclosing quadrilateral whose
total vertex gauge is at most \(3+2\sqrt2\), strictly smaller unless
\(K=H\). The bound is sharp, as a self-contained centered lower bound at
\(H\) shows. Up to an invertible linear map, this class consists exactly of
the origin-symmetric bodies having a side whose endpoints maximize the absolute
determinant of two points of the body. In particular, the strict bound holds
for every genuine origin-symmetric octagon having such an adjacent pair. The proof
compares two explicit quadrilaterals through radial segments contained in
the body; it applies directly to curved caps as well as polygons.
\end{abstract}
\PaperAssuranceStatus{The principal results are candidates under AIM-R
v2.6 Accepted \cite{AIMR}, supported by written proofs, substantive adversarial
AI component and manuscript review and exact finite checks. The established-status threshold
has not been met. The unrestricted equality value at \(H\), used only in
Corollary~\ref{cor:Vsharp}, is imported from \cite{Hvalue}.}

\section{Introduction and results}
For an origin-symmetric convex body \(K\subset\R^2\), its Minkowski gauge is
\(N_K(x)=\inf\{t\ge0:x\in tK\}\). Here a convex body is compact, convex
and has nonempty interior. If \(P\) is a convex polygon, write
\(\Phi_K(P)=\sum_{p\in\vertset P}N_K(p)\), where \(\vertset P\) means
the distinct actual extreme vertices. The vertex index introduced by Bezdek
and Litvak \cite{BL}, and its centered quadrilateral restriction, are
\begin{equation}\label{eq:VW}
\begin{split}
V(K)&=\inf\{\Phi_K(P):K\subseteq P,\ P\text{ a finite convex polygon}\},\\
W(K)&=\inf\{2(N_K(u)+N_K(v)): K\subseteq\conv\{\pm u,\pm v\},\
                         \det(u,v)\ne0\}.
\end{split}
\end{equation}
In particular \(V\le W\). Both quantities are invariant under invertible
linear transformations. Counting arbitrary finite generating lists instead
of actual vertices gives the same infimum for \(V\): redundant points can
be discarded without increasing their total nonnegative gauge.

Throughout, put
\begin{equation}\label{eq:DH}
D=\conv\{\pm e_1,\pm e_2\},\qquad
H=\conv\{\pm e_1,\pm e_2,\pm(e_1+e_2)\},\qquad C_*=\Cstar.
\end{equation}
The coordinate hexagon \(H\) is affine-regular; Euclidean regularity in
these coordinates is not asserted.
\begin{theorem}\label{thm:main}
If \(K=-K\) is a planar convex body with \(D\subseteq K\subseteq H\),
then \(W(K)\le C_*\). If \(K\ne H\), then \(W(K)<C_*\).
Moreover \(W(H)=C_*\), so equality in this normalized class holds exactly
at \(H\).
\end{theorem}
The same upper bound and pointwise strictness hold for \(V\), since \(V\le W\).
The theorem does not assert \(V(K)=W(K)\), and it does not identify all
optimal enclosing quadrilaterals. Strictness is pointwise; no uniform gap
over all proper intermediate bodies is asserted.

The class has an intrinsic description. For an origin-symmetric body \(L\), let
\[
M(L)=\max_{x,y\in L}|\det(x,y)|.
\]
A \emph{side} means a nontrivial
maximal segment in the boundary on a supporting line, with its actual
endpoints.
\begin{proposition}\label{prop:normal}
An origin-symmetric planar convex body \(L\) admits an invertible linear normalization
\(D\subseteq K\subseteq H\) if and only if it has a side \([p,q]\)
with \(|\det(p,q)|=M(L)\).
\end{proposition}
\begin{corollary}\label{cor:octagon}
If an origin-symmetric convex polygon with exactly eight actual vertices
has a determinant-maximizing pair of adjacent vertices, then
\(V(K)\le W(K)<C_*\).
\end{corollary}
Indeed Proposition~\ref{prop:normal} supplies the normalization, and an
invertible linear map preserves the number of extreme vertices, so the
normalized octagon cannot equal \(H\).

Bezdek and Litvak proved the general planar upper bound \(V(K)\le6\)
\cite[Theorem 4.1]{BL}. The exact affine-regular value \(V(H)=C_*\)
was obtained in \cite{Hvalue}; the equality statement at six in the abstract
and Remark~2 of \cite{BL} is corrected there. The later hexagon-class result
\cite{Hclass} proves \(V=W\le C_*\) for symmetric hexagons.
Neither that theorem nor monotonicity of set inclusion supplies the present
result: an intermediate body may have arbitrarily many vertices or curved
caps, and both its gauge and its enclosure constraint change with the body.
Our upper-bound argument uses neither prior vertex-index theorem.

The mechanism is to build two enclosures, fixing an axis pair in each.
Segments inside \(K\) control the gauges of the two remaining vertex pairs.
The main difficulty is that a useful segment may point in the wrong radial
direction. The crossing comparison in Section~\ref{sec:comparison} shows
that the two choices cannot both fail: either a product contradiction or
a positive quadratic forces one enclosure strictly below the target.

\section{Geometric normalization}\label{sec:normal}
\begin{proof}[Proof of Proposition~\ref{prop:normal}]
Compactness makes \(M(L)\) an attained maximum, and nonempty interior gives
\(M(L)>0\). If \([p,q]\) is a qualifying side, its endpoints are independent.
Send \(p,q\) to \(e_2,-e_1\). Absolute determinants scale by a fixed positive
factor, so their maximum on the image is one. Comparing a point \((x,y)\)
with these endpoints gives \(|x|,|y|\le1\). The supporting line of the
side is now \(y-x=1\). The origin is on its inner side; symmetry gives the
opposite inequality. Thus
\[
K\subseteq\{(x,y):|x|\le1,\ |y|\le1,\ |x-y|\le1\}=H.
\]
The two endpoints and their negatives give \(D\subseteq K\).

Conversely, if \(D\subseteq K\subseteq H\), then
\[
K\cap\{y-x=1\}=H\cap\{y-x=1\}=[e_2,-e_1].
\]
The entire segment is present by convexity, and \(H\) permits no extension
on that supporting line. It is therefore an actual side with these endpoints.
The determinants of pairs of vertices of \(H\) lie in \(\{-1,0,1\}\).
Expressing both arguments as convex combinations and using bilinearity
shows \(|\det(x,y)|\le1\) for all \(x,y\in H\). Since
\(|\det(e_2,-e_1)|=1\), these side endpoints attain the maximum on \(K\).
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.5,line join=round]
\begin{scope}
\draw[gray,thick] (1,0)--(1,1)--(0,1)--(-1,0)--(-1,-1)--(0,-1)--cycle;
\draw[dashed] (1,0)--(0,1)--(-1,0)--(0,-1)--cycle;
\draw[thick] (1,0)--(.9,.75)--(.65,.95)--(0,1)--(-1,0)--(-.9,-.75)--(-.65,-.95)--(0,-1)--cycle;
\draw[very thick] (0,1)--(-1,0);
\node[above] at (.6,1.07) {\(H\)};
\node at (.1,.28) {\(D\)};
\node[right] at (.92,.55) {\(K\)};
\node[above left] at (0,1) {\(e_2\)};
\node[left] at (-1,0) {\(-e_1\)};
\end{scope}
\begin{scope}[xshift=3.5cm]
\draw[dashed] (1,0)--(.9,.75)--(.65,.95)--(0,1)--(-1,0)--(-.9,-.75)--(-.65,-.95)--(0,-1)--cycle;
\draw[thick] (1.2071,0)--(.5956,1.4934)--(-1.2071,0)--(-.5956,-1.4934)--cycle;
\draw[thick] (0,1)--(.65,.95);
\draw[dotted] (0,0)--(.5956,1.4934);
\node[above] at (.5956,1.4934) {\(v_1\)};
\node[right] at (1.2071,0) {\(\lambda e_1\)};
\node[left] at (0,1) {\(e_2\)};
\node[right] at (.65,.95) {\(q\)};
\node at (-.65,-1.12) {\(Q_1\)};
\end{scope}
\end{tikzpicture}
\caption{Left: a proper intermediate body, with the forced side
\([e_2,-e_1]\) emphasized. Right: its enclosure \(Q_1\); a segment
\([e_2,q]\subset K\) meets the ray through \(v_1\), bounding its gauge.
The illustrated polygon is \(\conv\{\pm e_1,\pm e_2,
\pm(9/10,3/4),\pm(13/20,19/20)\}\).}
\label{fig:construction}
\end{figure}

\section{Two explicit enclosures}\label{sec:enclosures}
Set
\begin{equation}\label{eq:constants}
\rho=\sqrt2,\qquad \lambda=\frac{1+\rho}{2},\qquad
\delta=\lambda-1,\qquad \mu=1+\frac1\rho=\rho\lambda.
\end{equation}
Then \(2(\lambda+\mu)=C_*\). Assume throughout this section that
\(D\subseteq K\subseteq H\). Outside \(D\), the points of \(K\) lie
in the first and third quadrants; in the first their coordinates lie in
\([0,1]\). Put
\begin{equation}\label{eq:Y}
\begin{split}
Y_1&=\max\left(1,\max_{(x,y)\in K,\ x,y\ge0}
             \frac{2\lambda y}{(1+y)\lambda-x}\right),\\
Y_2&=\max\left(1,\max_{(x,y)\in K,\ x,y\ge0}
             \frac{2\lambda x}{(1+x)\lambda-y}\right).
\end{split}
\end{equation}
Every denominator is at least \(\lambda-1>0\). Compactness gives attained
maxima, including for nonpolygonal caps. For
\(f(x,y)=2\lambda y/((1+y)\lambda-x)\),
\[
f_x=\frac{2\lambda y}{((1+y)\lambda-x)^2}\ge0,\qquad
f_y=\frac{2\lambda(\lambda-x)}{((1+y)\lambda-x)^2}>0.
\]
Hence \(1\le Y_i\le f(1,1)=\mu<2\).
\begin{lemma}\label{lem:Q}
Both quadrilaterals
\[
Q_1=\conv\{\pm(\lambda,0),\pm(\lambda(Y_1-1),Y_1)\},\qquad
Q_2=\conv\{\pm(0,\lambda),\pm(Y_2,\lambda(Y_2-1))\}
\]
contain \(K\). Their fixed axis-vertex pairs have gauge \(\lambda\). If either
\(Y_i=1\), its quadrilateral has cost \(2(\lambda+1)<C_*\).
\end{lemma}
\begin{proof}
The strip representation of \(Q_1\) is
\begin{equation}\label{eq:strips}
\left|x/\lambda+(2/Y_1-1)y\right|\le1,\qquad
\left|-x/\lambda+y\right|\le1.
\end{equation}
On the first-quadrant cap the first expression is nonnegative, and its upper
bound is precisely the defining inequality for \(Y_1\). The second lies in
\([-1/\lambda,1]\). Both absolute inequalities hold on \(D\), as its four
vertices show, and central symmetry handles the third-quadrant cap. This
covers all of \(K\). Coordinate exchange proves the claim for \(Q_2\).
The vertex representatives of \(Q_1\) have determinant \(\lambda Y_1>0\),
so all four are distinct extreme vertices, even when \(Y_1=1\).
The inclusions imply \(N_K(e_i)=1\); homogeneity gives the axis gauges.
For \(Y_i=1\), the nonaxis pair is a unit axis pair as well.
\end{proof}

\begin{lemma}[Radial segment estimate]\label{lem:radial}
If \(q=(c,d)\in K\), \(c>0\), and \(v=(v_x,v_y)\) has positive
coordinates with \(dv_x\le cv_y\), then
\begin{equation}\label{eq:radial}
N_K(v)\le v_y+\frac{1-d}{c}v_x.
\end{equation}
\end{lemma}
\begin{proof}
Write
\[
v=\frac{v_x}{c}q+\left(v_y-\frac{dv_x}{c}\right)e_2.
\]
Both coefficients are nonnegative. Dividing by their positive sum places
the result in \([e_2,q]\subseteq K\). Their sum is the right side of
\eqref{eq:radial}, proving the gauge bound. The segment need not be exposed.
\end{proof}

Suppose now \(Y_1,Y_2>1\). Choose any maximizing points
\(p=(a,b)\) for \(Y_1\) and \(q=(c,d)\) for \(Y_2\).
Their coordinates are positive: a zero numerator cannot give a value
greater than one, and on the other axis the ratio is \(2t/(1+t)\le1\).
Define
\begin{equation}\label{eq:deficits}
\begin{gathered}
h_1=a-\lambda(1-b)>0,\qquad h_2=d-\lambda(1-c)>0,\\
A=1-a,\qquad B=1-b,\qquad D_0=1-d,\qquad E=1-c.
\end{gathered}
\end{equation}
The strict positivity of \(h_i\) follows by cross multiplication from
\(Y_i>1\). The nonaxis vertices satisfy
\[
\frac{v_{1x}}{v_{1y}}=\frac{h_1}{2b},\qquad
\frac{v_{2y}}{v_{2x}}=\frac{h_2}{2c}.
\]
With \(T_1=(1+b)\lambda-a>0\), direct expansion gives
\begin{equation}\label{eq:costidentity}
\begin{split}
\mu-Y_1&=\frac{2\lambda(A+\delta B)}{\rho T_1},\qquad
\lambda(Y_1-1)=\frac{\lambda h_1}{T_1},\\
\mu-\{Y_1+k\lambda(Y_1-1)\}
 &=\frac{\lambda}{T_1}\{\rho(A+\delta B)-kh_1\}.
\end{split}
\end{equation}
Thus a segment bound \(N_K(v_1)\le Y_1+k\lambda(Y_1-1)\) gives
\[
\Phi_K(Q_1)\le C_*-\frac{2\lambda}{T_1}
\{\rho(A+\delta B)-kh_1\}.
\]
Positivity of the bracket gives a strict bound for the total enclosure cost.
The coordinate-exchanged identity applies to \(Q_2\).

\section{Why one enclosure is cheap}\label{sec:comparison}
\subsection{The easy orientations}
For any maximizing \(p\), one has \(h_1\le a\), hence
\(h_1/(2b)\le a/b\): the segment \([e_2,p]\) meets the direction condition
without needing \(a\le b\). If \(a\le b\), then \(A\ge B\), and
Lemma~\ref{lem:radial} with \(k=B/a\) gives
\[
kh_1\le B\le\rho(A+\delta B).
\]
If \(B>0\), the second inequality is strict because
\(\rho(1+\delta)=\mu>1\). If \(B=0<A\), it is also strict.
The sole non-strict possibility is \(A=B=0\): then \(p=(1,1)\) and
\(D\subseteq K\), symmetry and convexity force \(K=H\).
The orientation \(d\le c\) is settled in the same way by coordinate exchange.

\subsection{At least one cross-segment is available}
It remains to treat \(a>b\) and \(d>c\); hence \(0<b,c<1\), so
\(B,E>0\). The segments \([e_2,q]\) and \([e_1,p]\) give the respective
gauge bounds exactly under the ray conditions
\begin{equation}\label{eq:rays}
G_1:\ dh_1\le2bc,\qquad G_2:\ ah_2\le2bc.
\end{equation}
Under \(G_1\), a sufficient strict cost condition for \(Q_1\) is
\begin{equation}\label{eq:C1}
D_0h_1<\rho c(A+\delta B);
\end{equation}
under \(G_2\), that for \(Q_2\) is
\begin{equation}\label{eq:C2}
Ah_2<\rho b(D_0+\delta E).
\end{equation}
These follow from \eqref{eq:costidentity} with \(k=D_0/c\) and its
coordinate-exchanged counterpart with \(k=A/b\).

Suppose both ray conditions fail. Put \(x=b/a\), \(y=c/d\), in \((0,1)\).
Since \(a,d\le1\),
\[
\lambda x-\delta\ge h_1/a>2xy,\qquad
\lambda y-\delta\ge h_2/d>2xy.
\]
After exchanging roles if necessary, assume \(x\le y\). Then
\(2x^2-\lambda x+\delta<0\). This is impossible: its leading coefficient
is positive and its discriminant is
\[
\lambda^2-8\delta=\frac{19-14\sqrt2}{4}<0.
\]
Thus at least one of \(G_1,G_2\) holds, with equality in a ray condition
included in the available case.

\subsection{Both cross-segments are available}
The crux is that the two cost conditions cannot both fail. If \(A=0\),
\eqref{eq:C2} is strict since \(b,E,\delta>0\); if \(D_0=0\),
\eqref{eq:C1} is strict since \(c,B,\delta>0\).
Otherwise \(AD_0>0\). If neither \eqref{eq:C1} nor \eqref{eq:C2} is
strict, multiplying their reversed weak inequalities yields
\[
AD_0h_1h_2\ge2bc(A+\delta B)(D_0+\delta E)\ge2bcAD_0.
\]
But the identities
\[
h_1=b-A-\delta B\le b,\qquad h_2=c-D_0-\delta E\le c
\]
bound the left side by \(bcAD_0>0\), a contradiction.
Consequently one available enclosure has strict cost below \(C_*\).

\subsection{One cross-segment is unavailable}
Suppose \(G_1\) fails; \(G_2\) holds by the preceding argument. Set
\(y=c/d\). Failure of \(G_1\) gives
\[
A<b(\lambda-2y)-\delta.
\]
Since \(A\ge0\), \(b\le1\), and \(\lambda-\delta=1\), this forces \(y<1/2\) and
\[
\frac Ab<\lambda-2y-\frac\delta b\le1-2y.
\]
Using \(h_2>0\), the desired difference for \eqref{eq:C2} therefore satisfies
\begin{align*}
\rho(D_0+\delta E)-(A/b)h_2
&>F(d,y),\\
F(d,y)&=\rho[\lambda-d(1+\delta y)]
 -(1-2y)[d(1+\lambda y)-\lambda].
\end{align*}
For \(0<y<1/2\),
\[
\frac{\partial F}{\partial d}
=-\rho(1+\delta y)-(1-2y)(1+\lambda y)<0.
\]
Thus \(d\le1\) gives
\[
F(d,y)\ge F(1,y)=\frac12-\left(\frac12+\rho\right)y+(1+\rho)y^2>0.
\]
The last quadratic has positive leading coefficient and discriminant
\(1/4-\sqrt2<0\). This proves the strict second cost condition.
Coordinate exchange handles failure of \(G_2\).

Every proper body is now covered, including zero deficits, boundary ray
directions and arbitrary tied maximizing choices. An actual enclosure has
strict cost below \(C_*\); no optimizer-attainment result for \(W\) is needed.
For \(K=H\), both \(Y_i=\mu\), and the constructed quadrilaterals have
cost \(C_*\). This proves the upper bound and strictness in
Theorem~\ref{thm:main}. The following lower bound completes its sharpness.

\section{The centered hexagon value and unrestricted consequence}\label{sec:sharp}
The value \(W(H)=C_*\) is already contained in
\cite[Theorem 1.1]{Hvalue}. For completeness we expand the short centered
argument from \cite[Lemma 7.1]{Hclass}; the gauge is
\(N_H(x,y)=\max(|x|,|y|,|x-y|)\).
\begin{lemma}\label{lem:H}
Every centered quadrilateral containing \(H\) has cost at least \(C_*\).
\end{lemma}
\begin{proof}
\emph{Tightening strips.} For fixed independent strip normals with matrix
\(M\), put \(u=M^{-1}e_1\), \(v=M^{-1}e_2\). Halfwidths \(h_1,h_2>0\)
give vertices \(\pm(h_1u+h_2v),\pm(h_1u-h_2v)\). Their cost is
\[
2\{N_H(h_1u+h_2v)+N_H(h_1u-h_2v)\}.
\]
It is separately convex and even in each halfwidth, hence nondecreasing on
each nonnegative half-line: for an even convex function \(g\) and
\(0\le a\le b\), write \(a\) as a convex combination of \(b,-b\) to get
\(g(a)\le g(b)\). Reduce both halfwidths to the positive support
values of \(H\). Containment is preserved and cost does not increase.
After positive rescaling, the two normals lie on \(\partial H^\circ\), where
\[
H^\circ=\{(a,b):|a|\le1,\ |b|\le1,\ |a+b|\le1\}.
\]

\emph{Normal pairs.} Representatives of the three opposite polar-edge pairs are
\[
E_1=\{(1-t,t):0\le t\le1\},\quad
E_2=\{(-s,1):0\le s\le1\},\quad
E_3=\{(1,-s):0\le s\le1\}.
\]
The primal symmetries \((x,y)\mapsto(y,x)\) and
\((x,y)\mapsto(x,x-y)\) act on normals by
\((a,b)\mapsto(b,a)\) and \((a,b)\mapsto(a+b,-b)\).
On the opposite edge pairs, coordinate interchange fixes \(E_1\) and
exchanges \(E_2,E_3\). The second map exchanges \(E_1,E_3\) and fixes
\(E_2\) up to sign. These two transpositions generate all permutations of
the three opposite edge pairs.
Changing the sign of a normal leaves its strip unchanged, so there are
only the same-edge and different-edge cases. Polar vertices may be assigned
to either incident edge; endpoints are included. Dependent normal pairs
are excluded because they do not define a bounded quadrilateral.

\emph{Same edge.} Take \((1-t,t),(1-s,s)\), \(0\le t<s\le1\).
Solving for the intersections with strip values \((1,1)\) and \((1,-1)\)
gives representative vertices
\[
(1,1),\qquad \frac{(s+t,s+t-2)}{s-t}.
\]
The first gauge is one. At the second point, the term
\(|x-y|=2/(s-t)\) dominates \(|x|,|y|\), since \(0\le s+t\le2\).
Thus its gauge is \(2/(s-t)\), and the cost is at least six.

\emph{Different edges.} Take \((1-t,t),(-s,1)\), \(0\le t,s\le1\).
Set \(u=1-s\), \(v=t\), \(\Delta=1-uv>0\). The same two intersections are
\[
\frac{(1-v,2-u-v)}{\Delta},\qquad
\frac{(1+v,v-u)}{\Delta}.
\]
At the first point, \(0\le x\le y\), so its gauge is
\(y=(2-u-v)/\Delta\). At the second,
\(|x|=(1+v)/\Delta\), \(|x-y|=(1+u)/\Delta\), and
\(|y|\le1/\Delta\). Its gauge is therefore
\((1+\max(u,v))/\Delta\). The doubled sum is symmetric in \(u,v\);
assume \(u\ge v\), so \(v<1\). The cost of the tightened quadrilateral is
\[
\frac{2\{(2-u-v)+(1+u)\}}{1-uv}
=\frac{2(3-v)}{1-uv}
\ge\frac{2(3-v)}{1-v^2}.
\]
Indeed \(1-uv\le1-v^2\), and both denominators are positive.
For \(z=2/(1-v)\ge2\), this equals
\[
z+\frac{2z}{z-1}=3+(z-1)+\frac2{z-1}\ge3+2\sqrt2.
\]
Equality is feasible at \(u=v=3-2\sqrt2\). For different-edge normals,
\(u=0\) or \(v=0\) gives cost six; \(u=1,v<1\) gives
\(2+4/(1-v)\), and the exchanged endpoint is analogous.
The corner \((1,1)\) is dependent. All independent endpoint cases are thus
included, so tightening proves the lower bound for every original enclosure.
\end{proof}
The matching enclosure in Lemma~\ref{lem:Q}, with \(Y_1=\mu\), has
vertex-pair gauges \(\lambda,\mu\) at \(H\); hence \(W(H)=C_*\).
This lower bound does not use a result about unrestricted enclosures.

\begin{corollary}\label{cor:Vsharp}
Using the earlier value \(V(H)=C_*\) from \cite[Theorem 1.1]{Hvalue},
the sharp maximum of \(V\) over \(D\subseteq K\subseteq H\) is also \(C_*\),
attained only at \(H\).
\end{corollary}
This is an application of the cited unrestricted theorem, not a consequence
of the centered lower bound alone. For every proper \(K\), strictness follows
from \(V(K)\le W(K)<C_*\).

\section{Scope, further extensions, and assurance}
\paragraph{Scope and further directions.}
The theorem covers compact origin-symmetric bodies in the stated inclusion
interval and their invertible linear images, including curved caps. It gives
the adjacent-pair octagon consequence but does not treat every origin-symmetric
octagon, bodies with no qualifying side, or the all-body inequality
\(V(K)\le C_*\). The comparison of two explicit enclosures, rather than a
general monotonicity principle or a polygon approximation, is the new mechanism.

\paragraph{Research standard, status and verification.}
The results have candidate status under AIM-R v2.6 Accepted \cite{AIMR}.
The written argument covers compactness, construction, ray feasibility and
strictness, and includes the complete centered lower bound. Corollary~\ref{cor:Vsharp}
imports the earlier unrestricted hexagon theorem. Exact tests support the
constructions on finite inputs; they are not a proof for all bodies. The
universal arguments have not met the established-status threshold by qualified
human examination or complete mechanical proof. No formalization is claimed.

\paragraph{AI assistance and actual human assessment.}
Codex assisted with proof development, programming and exposition. ChatGPT
provided substantive adversarial component review, an independently
implemented exact checker, and a fresh-context exposition audit. Claude (Anthropic) provided substantive adversarial
review of the preceding manuscript. The report records the actual scopes and the
checked clarification successors. Robert Barritz directed the work and retains release and correction
responsibility. No human mathematician has examined these proofs.

\paragraph{Tools and computational resources.}
Finite checks use Python's standard library and exact arithmetic in
\(\mathbb Q(\sqrt2)\). No solver, accelerator, network or external AI service
is needed for their replay. Earlier numerical exploration is not a proof input.
The report gives actual environments, tested counts and scope limits.

\paragraph{Reproducibility and supporting material.}
The accompanying archive is
\begin{quote}\small\nolinkurl{PLANAR_ONE_QUADRANT_SUPPORT_V1_20261030.zip}.\end{quote}
Its \texttt{README.txt} gives identity and mathematical replay routes.
The Verification and Reproducibility Report is
\begin{quote}\small\nolinkurl{report/PLANAR_ONE_QUADRANT_REPORT_V1_20261030.pdf}.\end{quote}
The support includes article sources,
the earlier unrestricted dependency, exact checks, the claim map and the
Public Research Assurance Record. The proof of the new upper bound is fully
contained in this article.

\paragraph{Reuse and declarations.}
Original article text, code and data are offered under CC0 1.0 Universal;
cited works and software retain their own rights.
\paragraph{Corrections.}
Reports may be submitted at \url{https://tally.so/r/XxVr7O}, identifying
this edition and the affected statement. Released editions will be preserved
and substantive corrections linked to the affected versions under the response
process recorded in the support.


\begin{thebibliography}{9}
\bibitem{BL} K. Bezdek and A. E. Litvak, On the vertex index of convex bodies,
\emph{Adv. Math.} \textbf{215} (2007), 626--641.
\href{https://doi.org/10.1016/j.aim.2007.04.016}{doi:10.1016/j.aim.2007.04.016}.
Public text: \href{https://arxiv.org/abs/1110.4334v1}{arXiv:1110.4334v1}.
\bibitem{Hvalue} R. Barritz, The vertex index of the affine-regular hexagon,
preprint, version 1, 28 October 2026.
\href{https://doi.org/10.5281/zenodo.23733326}{doi:10.5281/zenodo.23733326}.
\bibitem{Hclass} R. Barritz, The vertex index of centrally symmetric hexagons,
preprint, version 1, 29 October 2026.
\href{https://doi.org/10.5281/zenodo.23769831}{doi:10.5281/zenodo.23769831}.
\bibitem{AIMR} R. Barritz, AI Assisted Mathematical Research Public Release
Standard (AIM-R Standard), v2.6 Accepted, adopted 22 October 2026.
\href{https://doi.org/10.5281/zenodo.23575097}{doi:10.5281/zenodo.23575097}.
\end{thebibliography}
\end{document}